\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Gr}{\mathcal G}
\newcommand{\Alt}{\operatorname{Alt}}

\title[Intermediate growth and trivial Schur multiplier]{A group of intermediate growth\\ with trivial Schur multiplier}
\author{Chris Ozols}
\date{December 27, 2026}

\begin{document}

\begin{abstract}
We construct a finitely generated group of intermediate growth whose Schur multiplier is trivial. This answers Problem 17.87 of the Kourovka Notebook, posed by R.~Mikhailov, which asks for a group of intermediate growth with finitely generated Schur multiplier. The group is the universal central extension of an explicit finitely generated perfect group built from the first Grigorchuk group. The same argument applies to every finitely generated perfect group of intermediate growth. The main theorem has been checked in Lean~4. An earlier answer by the same route, with a different starting group, is in a public research archive of Kinyon and Urban. The proof was found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

A finitely generated group has \emph{intermediate growth} if the number of its elements of word length at most $n$ grows faster than every polynomial in $n$ and slower than every exponential $c^n$ with $c>1$. The first examples are due to Grigorchuk~\cite{Gri84}. The \emph{Schur multiplier} of a group $G$ is $H_2(G;\Z)$. For the first Grigorchuk group $\Gr$ it is an infinite elementary abelian $2$-group \cite{Gri99}, so it is not finitely generated.

Problem 17.87 of the Kourovka Notebook~\cite{Kou}, posed by R.~Mikhailov, reads: ``Construct a group of intermediate growth with finitely generated Schur multiplier.'' We prove the following.

\begin{theorem}\label{thm:main}
There is a finitely generated perfect group $E$ of intermediate growth whose Schur multiplier $H_2(E;\Z)$ is trivial.
\end{theorem}

The group $E$ is explicit. It is the universal central extension of a perfect group $Q$ that is generated by a finite subset of $\Gr^5\rtimes\Alt(5)$ and is defined in Section~\ref{sec:Q}. The passage from $Q$ to $E$ works in general.

\begin{theorem}\label{thm:general}
Let $Q$ be a finitely generated perfect group of intermediate growth and let $p\colon E\to Q$ be its universal central extension. Then $E$ is a finitely generated perfect group of intermediate growth, and $H_2(E;\Z)=0$. Moreover, for every subgroup $Z_0$ of $\ker p\cong H_2(Q;\Z)$, the group $E/Z_0$ is a finitely generated perfect group of intermediate growth with $H_2(E/Z_0;\Z)\cong Z_0$.
\end{theorem}

The main point is that the growth does not become exponential even if $\ker p$ is infinitely generated. This is a special case of a lemma of Zheng \cite[Lemma~3.1]{Zhe20}: a finitely generated FC-central extension of a group of subexponential growth has subexponential growth. She applies it to $F/[F,R]$ for a finitely generated group $F/R$ with $F$ free of finite rank \cite[Example~3.4]{Zhe20}, and notes that this group contains the Schur multiplier of $F/R$ in its center. The remaining step is to choose $F/R$ perfect and to pass to the commutator subgroup, whose own Schur multiplier is trivial. We include a short proof of the growth estimate in the central case.

Finitely generated perfect groups of intermediate growth were already known. Nekrashevych~\cite{Nek18} constructed simple ones. So the existence of a group as in Theorem~\ref{thm:main} follows in a few lines from known results. Let $P$ be one of his groups and let $\widetilde P$ be its universal central extension. Then $\widetilde P$ is finitely generated (see Lemma~\ref{lem:uce}), its Schur multiplier is trivial by a standard fact, which Bridson states for all perfect groups \cite[Proposition~2.3]{Bri19}, and its growth is intermediate by Zheng's lemma. Exactly this deduction, with $P$ a simple group of Nekrashevych and with full proofs of the facts about central extensions and of the growth estimate, is in the public archive of the Kourovka Notebook experiment organized by Kinyon and Urban \cite{KU26}, in a file dated September~11, 2026. We learned of it after the first version of this paper was posted. So the answer to Problem 17.87 is not new here. What this paper adds is a different starting group and a formal proof. We use the group $Q$ because it is elementary to describe, and we include proofs of the facts about central extensions and of the growth estimate. The group $E$ of Theorem~\ref{thm:main} is not finitely presented; see Remark~\ref{rem:fp}.

\section{A perfect group of intermediate growth}\label{sec:Q}

For a finite symmetric generating set $S$ of a group $G$, let $B_G(n)$ be the set of elements that are products of at most $n$ elements of $S$, and let $v_G(n)=|B_G(n)|$. Whether $G$ has intermediate growth does not depend on $S$. We write $[x,y]=xyx^{-1}y^{-1}$.

The first Grigorchuk group $\Gr$ acts on finite binary words. It is generated by the involutions $a,b,c,d$, where $a$ changes the first letter, and $b=(a,c)$, $c=(a,d)$, $d=(1,b)$ fix the first letter and act on the remainder of the word by the first or the second coordinate, according to whether the first letter is $0$ or $1$. It has intermediate growth \cite{Gri84}; see also \cite[Theorem~1.1]{Bar98}. Let $S=\{a,b,c,d\}$.

Let $\Alt(5)$ act on $\Gr^5$ by permuting coordinates. For $s\in S$ and $i\ne j$ in $\{1,\dots,5\}$, let $e_{ij}(s)\in\Gr^5$ have $s$ in position $i$, $s^{-1}$ in position $j$, and the identity elsewhere. Let
\[
 T=\{e_{ij}(s): s\in S,\ i\neq j\}\cup(\Alt(5)\setminus\{1\})\subset \Gr^5\rtimes\Alt(5),\qquad Q=\langle T\rangle .
\]
The set $T$ is finite and symmetric.

\begin{proposition}\label{prop:Q}
The group $Q$ is perfect and has intermediate growth.
\end{proposition}

\begin{proof}
Let $\pi\colon Q\to Q/[Q,Q]$ be the quotient map. The group $\Alt(5)$ is perfect, so $\pi$ is trivial on it. Fix $s\in S$. Since $\Alt(5)$ is $2$-transitive, the elements $e_{ij}(s)$ with $i\neq j$ are conjugate in $Q$, so they have a common image $x$ under $\pi$. From
\[
 e_{12}(s)\,e_{23}(s)=e_{13}(s)
\]
we get $x^2=x$, so $x=1$. Hence $\pi$ is trivial on $T$, and $Q$ is perfect.

Suppose $g=s_1\cdots s_m$ in $\Gr$ with $m\le n$ and all $s_i\in S$. The first coordinate of $e_{12}(s_1)\cdots e_{12}(s_m)$ is $g$. Therefore $v_\Gr(n)\le v_Q(n)$, and $v_Q$ grows faster than every polynomial. Conversely, take a product of at most $n$ elements of $T$ and move all permutations to the right. Moving a permutation past an element $e_{ij}(s)$ only changes the pair $(i,j)$. The result is an element of $\Gr^5$, each of whose coordinates is a product of at most $n$ elements of $S$, times a permutation. Hence $v_Q(n)\le 60\,v_\Gr(n)^5$, and $\log v_Q(n)/n\to0$.
\end{proof}

\section{The universal central extension}\label{sec:E}

In this section $Q$ is any perfect group generated by a finite symmetric set $T$. Let $F$ be the free group on $T$, let $R$ be the kernel of $F\to Q$, and put
\[
 C=F/[F,R],\qquad E=[C,C]=[F,F]/[F,R].
\]
Let $p\colon E\to Q$ be the restriction of $C\to Q$. The following facts are standard; see \cite[\S5]{Mil71} or \cite[\S6.9]{Wei94}. We include the short proofs because it matters here that $E$ is finitely generated.

\begin{lemma}\label{lem:uce}
\begin{enumerate}
\item[(i)] The map $p$ is surjective with central kernel, $E$ is perfect, and $\ker p\cong H_2(Q;\Z)$.
\item[(ii)] The group $E$ is generated by any set of lifts of the elements of $T$. In particular, it is finitely generated.
\item[(iii)] For every central extension $q\colon Y\to Q$ there is a unique homomorphism $f\colon E\to Y$ with $qf=p$.
\item[(iv)] Every central extension of $E$ splits, and $H_2(E;\Z)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The kernel $K=R/[F,R]$ of $C\to Q$ is central. Since $Q$ is perfect, $E=[C,C]$ maps onto $Q$, so $C=EK$. As $K$ is central, $E=[C,C]=[EK,EK]=[E,E]$. The kernel of $p$ is $(R\cap[F,F])/[F,R]$, which is $H_2(Q;\Z)$ by Hopf's formula \cite[Theorem~6.8.8]{Wei94}.

(ii) Let $M\le E$ be generated by lifts of the elements of $T$. Then $E=M\ker p$ with $\ker p$ central, so $E=[E,E]=[M,M]\le M$.

(iii) Lift the free basis $T$ of $F$ to $Y$. The resulting homomorphism $F\to Y$ over $Q$ sends $R$ into the central subgroup $\ker q$, so it is trivial on $[F,R]$. It therefore induces a map on $C$, and its restriction to $E$ is $f$. If $f_1$ and $f_2$ are two such maps, then $e\mapsto f_1(e)f_2(e)^{-1}$ is a homomorphism from the perfect group $E$ to the abelian group $\ker q$, so it is trivial.

(iv) Let $q\colon Y\to E$ be a central extension. We first show that $pq\colon Y\to Q$ is a central extension. Let $y\in\ker(pq)$. Then $q(y)$ is central in $E$, so $[y,t]\in\ker q$ for all $t\in Y$. Because $\ker q$ is central, $t\mapsto[y,t]$ is a homomorphism $Y\to\ker q$, and it is trivial on $\ker q$. It factors through $Y/\ker q\cong E$, which is perfect, so it is trivial. Thus $y$ is central. By (iii) there is $f\colon E\to Y$ with $pqf=p$. Both $qf$ and the identity are maps $E\to E$ over $Q$, so $qf=1_E$ by the uniqueness in (iii). Hence $q$ splits.

Now apply the construction of this section and part (i) to $E$ in place of $Q$, using any free presentation of $E$. This gives a perfect group $Y$ and a central extension $q\colon Y\to E$ with kernel $H_2(E;\Z)$. It splits, so $Y\cong\ker q\times E$. Then $\ker q$ is a quotient of the perfect group $Y$, so it is perfect. It is also abelian, so it is trivial.
\end{proof}

\section{Growth of central extensions}

\begin{proposition}[central case of {\cite[Lemma~3.1]{Zhe20}}]\label{prop:growth}
Let $p\colon E\to Q$ be a surjective homomorphism with central kernel, where $E$ is finitely generated. If $Q$ has subexponential growth, meaning that $\frac1n\log v_Q(n)\to0$, then so does $E$.
\end{proposition}

\begin{proof}
Fix a finite symmetric generating set of $E$ and use its image as the generating set of $Q$, so that $p(B_E(n))=B_Q(n)$. Choose a map of sets $\sigma\colon Q\to E$ with $p\sigma=1_Q$. Fix $j\ge1$ and let
\[
 A_j=\{\sigma(p(u))^{-1}u : u\in B_E(j)\}.
\]
This is a finite subset of $\ker p$. Its size depends on $j$ but not on $n$.

Let $n\ge1$ and $k=\lceil n/j\rceil$. Every element of $B_E(n)$ is a product $u_1\cdots u_k$ with $u_i\in B_E(j)$. Write $u_i=\sigma(q_i)a_i$ with $q_i=p(u_i)\in B_Q(j)$ and $a_i\in A_j$. The $a_i$ are central, so
\[
 u_1\cdots u_k=\sigma(q_1)\cdots\sigma(q_k)\cdot a_1\cdots a_k .
\]
There are at most $v_Q(j)^k$ possible values of the first factor. The second factor depends only on how often each element of $A_j$ occurs among $a_1,\dots,a_k$, so it has at most $(k+1)^{|A_j|}$ possible values. Hence
\[
 v_E(n)\le v_Q(j)^{k}\,(k+1)^{|A_j|}.
\]
With $j$ fixed, this gives $\limsup_{n\to\infty}\frac1n\log v_E(n)\le\frac1j\log v_Q(j)$. The right-hand side tends to $0$ as $j\to\infty$.
\end{proof}

No finiteness assumption is made on $\ker p$.

\section{Proofs of the theorems}

\begin{proof}[Proof of Theorem~\ref{thm:general}]
The universal central extension is unique up to isomorphism over $Q$, so we may use the construction of Section~\ref{sec:E}. By Lemma~\ref{lem:uce}, $E$ is finitely generated and perfect, and $H_2(E;\Z)=0$. By Proposition~\ref{prop:growth} it has subexponential growth. If the image of a generating set of $E$ is used to generate $Q$, then $v_E(n)\ge v_Q(n)$, so $v_E$ grows faster than every polynomial. Thus $E$ has intermediate growth.

Let $Z_0\le\ker p$. The group $E/Z_0$ is a quotient of $E$ and maps onto $Q$, so it is finitely generated and perfect, and its growth lies between those of $Q$ and $E$, so it is intermediate. The map $E\to E/Z_0$ is a central extension with $E$ perfect, and every central extension of $E$ splits. By the recognition criterion \cite[6.9.7]{Wei94} it is the universal central extension of $E/Z_0$, so its kernel $Z_0$ is isomorphic to $H_2(E/Z_0;\Z)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Theorem~\ref{thm:general} to the group $Q$ of Proposition~\ref{prop:Q}.
\end{proof}

\begin{remark}
The same construction gives a multiplier of order $2$. The projection $Q\to\Alt(5)$ is a retraction, so $H_2(\Alt(5);\Z)\cong\Z/2$ \cite[Example~6.9.10]{Wei94} is a direct summand of $H_2(Q;\Z)$. Taking $Z_0$ to be this summand in Theorem~\ref{thm:general}, we obtain a finitely generated perfect group $E/Z_0$ of intermediate growth with Schur multiplier $\Z/2$.
\end{remark}

\begin{remark}\label{rem:fp}
The group $E$ of Theorem~\ref{thm:main} is not finitely presented. The subgroup $E_0=p^{-1}(Q\cap\Gr^5)$ has index $60$ in $E$, and the first coordinate of $\Gr^5$ gives a homomorphism $E_0\to\Gr$. For each $s\in S$, a lift of $e_{12}(s)$ to $E$ lies in $E_0$ and maps to $s$, so this homomorphism is surjective. If $E$ were finitely presented, then $E_0$ would be too. Every finitely presented group that maps onto $\Gr$ is large, that is, it has a subgroup of finite index that maps onto a nonabelian free group \cite[Theorem~1.6]{BGH13}. Such a group has exponential growth, whereas $E_0$ has subexponential growth.
\end{remark}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
Theorem~\ref{thm:main} has been checked in Lean~4 with Mathlib. The formal statement concerns the specific group $E=[F,F]/[F,R]$ of Section~\ref{sec:E} for the group $Q$ of Section~\ref{sec:Q}. It asserts that $E$ is finitely generated, that $[E,E]=E$, that $E$ has intermediate growth, and that $H_2(E;\Z)=0$. It has no hypotheses. In particular, the formal proof includes the growth bounds for $\Gr$ that it needs. The proof uses only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Theorem~\ref{thm:general} in its general form and the remarks above have not been formalized. The files are available at \url{https://coldharvest.io/run/115}.

\subsection*{Use of AI}
The mathematics in this paper was produced by AI systems, as follows.
\begin{itemize}
\item Claude Opus 5.6 (Anthropic) wrote an outline with the whole strategy: the explicit perfect group, its universal central extension, and the growth estimate for central extensions.
\item GPT-6.3 Astra (OpenAI), given that outline, wrote and criticized the full proof in run 115 of ColdHarvest, a public record of AI attempts on open problems. The outline and the proof are both on the page of that run.
\item GPT-6.3 Astra wrote a first Lean proof, which assumed the growth bounds for $\Gr$ from \cite{Bar98}. Claude Opus 5.6 extended it to a proof without assumptions. GPT-6.3 Astra compared the formal statement with the problem.
\item Claude Opus 5.6 drafted the text of this paper from those sources. GPT-6.3 Astra checked the draft and suggested the two remarks after the proof of Theorem~\ref{thm:main}.
\end{itemize}
The author built ColdHarvest and directed the work. To our knowledge, no human expert has checked the proof.

\subsection*{Earlier work}
The problem was answered before this work was done, as explained in the introduction. The earlier answer was recorded on September~11, 2026, in the experiment organized by Michael Kinyon and Josef Urban \cite{KU26}, in which OpenAI's GPT-6 Astra conducted the research through Codex. The entry classifies the answer as a consequence of prior results and makes no claim of novelty. The proof given here was found without it. Our searches through December 24, 2026 missed this entry. The first version of this paper therefore overlooked an earlier answer and incorrectly identified Zheng's paper as the closest earlier work. Zheng's paper \cite{Zhe20} contains the growth estimate that both answers use. It does not mention Problem 17.87. The edition of the Kourovka Notebook dated December 14, 2026 lists the problem without a solution. We would be glad to hear of any other work that we missed.

\end{document}